\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,vmargin=0.80in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,tikz,xcolor}
\usepackage{cite}
\usepackage[colorlinks=true,linkcolor=blue!75!black,citecolor=green!45!black,urlcolor=blue!75!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{claim}{Claim}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\newcommand{\C}{\mathbb C}
\newcommand{\ket}[1]{\lvert #1\rangle}
\definecolor{wire}{HTML}{235A70}
\title{An exponential lower bound on the exact stabilizer rank}
\author{Yinchen Liu\thanks{Tsinghua University. \href{mailto:liuyinch23@mails.tsinghua.edu.cn}{\texttt{liuyinch23@mails.tsinghua.edu.cn}}}
\and
Huanyi Zhou\thanks{Tsinghua University. \href{mailto:zhouhuan24@mails.tsinghua.edu.cn}{\texttt{zhouhuan24@mails.tsinghua.edu.cn}}}}
\date{November 25, 2026}
\begin{document}
\maketitle
\begin{abstract}
For the single-qubit state $\ket T=(\ket0+e^{i\pi/4}\ket1)/\sqrt2$, we prove that the minimum number of stabilizer states in an exact linear decomposition of $\ket T^{\otimes n}$ grows exponentially in $n$. The proof combines the tripartite stabilizer normal form with a spectral point obtained from OpenAI's preprint on Euclidean geometry in the asymptotic spectrum of tensors.
\end{abstract}
\medskip
\noindent\textbf{AI disclosure.} The contributors had previously considered using spectral points to lower-bound stabilizer rank. ChatGPT Astra 6.2 obtained the exponential lower bound in Theorem~\ref{thm:main} by applying results from OpenAI's November 24, 2026 release~\cite{OAI}. ChatGPT also assisted with proof simplification, literature review, and writing. The contributors  substantially revised the manuscript, verified all mathematical arguments and citations, and take full responsibility for the paper.

\section{Introduction}
The $n$-qubit state space $(\C^2)^{\otimes n}$ has computational basis $\{\ket{x}:x\in\{0,1\}^n\}$. For $b\in\{0,1\}$, define the single-qubit Pauli operators by $X\ket b=\ket{1-b}$, $Z\ket b=(-1)^b\ket b$, $Y=iXZ$, and $I\ket b=\ket b$. The $n$-qubit Pauli group consists of $n$-fold tensor products of these operators multiplied by phases in $\{\pm1,\pm i\}$. A \emph{Clifford unitary} preserves this group under conjugation.
The \emph{stabilizer} of a pure $n$-qubit state $\ket{\psi}$ is the subgroup of Pauli operators $P$ satisfying $P\ket{\psi}=\ket{\psi}$.
The state $\ket{\psi}$ is a \emph{stabilizer state} if its stabilizer has order $2^n$, or equivalently if $\ket{\psi}=U\ket{0}^{\otimes n}$ for a Clifford unitary $U$~\cite[Theorem~1]{AG}.

Clifford gates, stabilizer-state preparations, and measurements of Hermitian Pauli operators are called \emph{stabilizer operations}. Circuits using these operations can be simulated efficiently on a classical computer~\cite{AG}. A pure state on qubits that is not a stabilizer state is called a \emph{magic state}. In the model of Bravyi and Kitaev~\cite{BK}, the standard magic state
\[
\ket T=\frac{\ket0+e^{i\pi/4}\ket1}{\sqrt2}
\]
is Bravyi and Kitaev's $H$-type state $\ket{A_0}$~\cite[\S~VI]{BK} and implements $T=\operatorname{diag}(1,e^{i\pi/4})$ by magic-state injection~\cite[\S~3.3]{MT}. For a nonzero vector $\ket{\psi}$ on $n$ qubits, the \emph{exact stabilizer rank} $\chi(\ket{\psi})$ is the smallest $r$ such that
\[
\ket{\psi}=\sum_{i=1}^r c_i \ket{s_i},\qquad c_i\in\C,\quad \ket{s_i}\text{ stabilizer states on }n\text{ qubits}.
\]
Low-rank decompositions of magic states are used in classical simulation algorithms for circuits with relatively few non-Clifford gates~\cite{BSS,BG,BBCCGH}.

Bravyi, Smith, and Smolin~\cite[App.~C]{BSS} proved that $\chi(\ket H^{\otimes n})=\Omega(\sqrt n)$, improved to $\Omega(n)$ by Peleg, Shpilka, and Volk~\cite[Thm.~1.1]{PSV}. Here $\ket H$ is the Hadamard $+1$ eigenstate, Clifford-equivalent to $\ket T$~\cite[App.~A.2]{PSV}. Lovitz and Steffan~\cite{LS} proved exponential lower bounds for certain products of nonidentical states. Mehraban and Tahmasbi~\cite{MT} proved a nearly quadratic lower bound for $\ket T^{\otimes n}$ at fixed Euclidean error $0<\delta<1$. Sinha and Lovitz~\cite{SL} extended it to tensor powers of any non-stabilizer single-qubit state. Qassim, Pashayan, and Gosset~\cite{QPG} bounded $\chi(\ket T^{\otimes n})$ by $O(2^{(\log_2 3)n/4})$. We use OpenAI's results~\cite{OAI} to prove the exponential lower bound conjectured in~\cite[\S~II]{BSS}.

\begin{theorem}\label{thm:main}
Under the Euclidean prices, exact extension, and geodesic extension results of~\cite[Theorems 1.1(1),(2) and 3.1(2), Corollary 3.4]{OAI}, there exists an absolute constant $c>0$ such that for every integer $n\ge1$,
\[
\chi(\ket T^{\otimes n})\ge 2^{cn}.
\]
\end{theorem}

\section{Proof of Theorem~\ref{thm:main}}
We use Strassen's asymptotic spectrum of tensors~\cite{Strassen}. Let $S$ be a finite set of at least two parties. A tensor on $S$ is a vector in $\bigotimes_{a\in S} V_a$, where the $V_a$ are finite-dimensional complex vector spaces. Given tensors $U\in\bigotimes_a V_a$ and $V\in\bigotimes_a W_a$, their direct sum $U\oplus V$ is obtained by embedding the two tensors in disjoint blocks of $\bigotimes_a(V_a\oplus W_a)$ and adding them. Their tensor product is grouped as an element of $\bigotimes_a(V_a\otimes W_a)$. We call $U$ a \emph{restriction} of $V$ if $U=(\bigotimes_a L_a)V$ for linear maps $L_a:W_a\to V_a$. In the following, we use plain letters $U,V$ for general tensors and ket notation $\ket{\cdot}$ for quantum states (viewed as tensors).

We next define spectral points. Intuitively, each spectral point is a potential function on tensors.
\begin{definition}[Spectral point]
A spectral point on $S$ is a nonnegative real-valued function $\phi$ on tensors on $S$, monotone under restrictions and satisfying
\[
\phi(0)=0,\qquad \phi(1)=1,\qquad \phi(U\oplus V)=\phi(U)+\phi(V),\qquad \phi(U\otimes V)=\phi(U)\phi(V),
\]
where $1$ is the scalar tensor with one-dimensional spaces at all parties.
\end{definition}
In particular, $\phi$ is invariant under nonzero scaling and invertible local linear maps, and has value $1$ on every nonzero product of local vectors. Since an ordinary sum is a restriction of a direct sum, $\phi(U+V)\le\phi(U)+\phi(V)$ for tensors in the same space.

We now show that proving the exponential lower bound on $\chi(\ket T^{\otimes n})$ reduces to constructing a spectral point $\phi$ satisfying certain pairwise constraints, together with a witness state $\ket{\Psi}$ having a sufficiently large value of $\phi(\ket{\Psi})$. Intuitively, this reduction relies on the tripartite stabilizer normal form of Bravyi, Fattal, and Gottesman~\cite{BFG}.

\paragraph{The stabilizer rank bound.}
Fix four parties $S=\{A,B,C,M\}$, where $M$ is an auxiliary party that always carries a one-dimensional space $\C^1$. For each positive integer $j$, put $V_j=(\C^{2^j})^{\otimes3}\otimes\C^1$, carrying $\C^{2^j}$ at each of $A,B,C$ and $\C^1$ at $M$. We identify $V_j$ with the $3j$-qubit space $(\C^{2^j})^{\otimes3}$ by dropping the one-dimensional factor at $M$. For distinct parties $a,b\in S$, write $\ket{E_{ab}}=\ket{00}+\ket{11}$ for the Einstein--Podolsky--Rosen (EPR) state on $a,b$ (with one-dimensional factors at the remaining parties), and write $\ket{G}=\ket{000}+\ket{111}\in V_1$ for the three-party Greenberger--Horne--Zeilinger (GHZ) state on $A,B,C$.

Suppose $\phi$ is a spectral point on $S$ satisfying
\begin{equation}\label{eq:epr}
\phi(\ket{E_{AB}}),\,\phi(\ket{E_{BC}}),\,\phi(\ket{E_{CA}})\le 2^{2/3}.
\end{equation}
Since $\ket{G}$ is a sum of two nonzero product vectors, subadditivity gives $\phi(\ket{G})\le 2$. By the tripartite stabilizer normal form~\cite[Section VI, Theorem 5]{BFG}, every stabilizer state $\ket{s}\in V_j$ is equivalent, under local Clifford unitaries on $A,B,C$, to a tensor product of $e$ pairwise EPR states among $\{A,B,C\}$, $g$ copies of $\ket{G}$, and local stabilizer states, with $2e+3g\le3j$. By~\eqref{eq:epr} and multiplicativity,
\[
\phi(\ket{s})\le (2^{2/3})^e\phi(\ket{G})^g\le 2^{2e/3+g}\le2^j.
\]
Now let $0\ne\ket{\psi}\in V_j$ and write a minimal stabilizer decomposition $\ket{\psi}=\sum_{i=1}^r c_i \ket{s_i}$ with $r=\chi(\ket{\psi})$, $c_i\neq 0$, and stabilizer states $\ket{s_i}\in V_j$. By subadditivity and invariance under nonzero scaling,
\begin{equation}\label{eq:rank}
\phi(\ket{\psi})\le\sum_{i=1}^r \phi(c_i \ket{s_i})=\sum_{i=1}^r \phi(\ket{s_i})\le r\,2^j
\quad\Longrightarrow\quad
\chi(\ket{\psi})\ge 2^{-j}\phi(\ket{\psi}).
\end{equation}
\paragraph{From a witness to $T$ states.}
By~\eqref{eq:rank} and multiplicativity of $\phi$, any state $\ket{\Psi}\in V_j$ with $2^{-j}\phi(\ket{\Psi})>1$ already satisfies $\chi(\ket{\Psi}^{\otimes n})\ge(2^{-j}\phi(\ket{\Psi}))^n$, so its stabilizer rank grows exponentially under tensor powers. Universality of Clifford and $T$ gates lets us transfer this lower bound to tensor powers of $\ket T$. Theorem~\ref{thm:main} therefore reduces to the following claim. For completeness, we include its derivation from Claim~\ref{clm:gap}.
\begin{claim}\label{clm:gap}
There exist a spectral point $\phi$ on $S=\{A,B,C,M\}$ satisfying~\eqref{eq:epr}, an integer $j\ge1$, and a state $\ket{\Psi}\in V_j$ such that $2^{-j}\phi(\ket{\Psi})>1$.
\end{claim}
\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Claim~\ref{clm:gap}]
Let $\phi$, $j$, and $\ket{\Psi}\in V_j$ be as in Claim~\ref{clm:gap}. For any spectral point, the sublevel sets $\{U\in V_j:\phi(U)\le b\}$ are closed in the Euclidean topology~\cite[arXiv v2, Corollary~2.4 and Section~3]{CHNVZ}, so the superlevel set $\mathcal O=\{U\in V_j:\phi(U)>2^j\}$ is open. By nonzero-scale invariance of $\phi$, the open set $\mathcal O$ contains the normalized state with its global-phase orbit $\{e^{i\theta}\ket{\Psi}/\|\ket{\Psi}\|_2:\theta\in\mathbb R\}$. Since states prepared from $\ket{0}^{\otimes 3j}$ by finite Clifford+$T$ circuits are dense in the unit sphere of $V_j$ up to global phase~\cite[Section~3]{Boykin}, there exists a finite Clifford+$T$ circuit using $t$ $T$ gates that prepares a state $\ket{\Phi}\in V_j$ lying in $\mathcal O$, i.e., with $\phi(\ket{\Phi})>2^j$. Because every stabilizer state $\ket{s}\in V_j$ satisfies $\phi(\ket{s})\le 2^j$, we necessarily have $t\ge1$.

By standard magic-state injection~\cite[Section 3.3]{MT}, this circuit can be implemented on $\ket{0}^{\otimes 3j}\otimes\ket T^{\otimes t}$ using postselected stabilizer operations, producing a nonzero scalar multiple of $\ket{\Phi}$. Since Clifford unitaries, stabilizer-state preparations, and fixed-outcome Pauli measurements map each stabilizer state to a scalar multiple of a stabilizer state or to zero~\cite{AG}, they cannot increase exact stabilizer rank on a nonzero output. Moreover, tensoring minimal decompositions shows that $\chi$ is submultiplicative under tensor products. Repeating the preparation $n$ times in parallel and applying~\eqref{eq:rank} to $\ket{\Phi}^{\otimes n}\in V_{jn}$ together with multiplicativity of $\phi$, we obtain
\[
\chi(\ket T^{\otimes n})^t
\ge\chi(\ket T^{\otimes tn})
\ge\chi(\ket{\Phi}^{\otimes n})
\ge 2^{-jn}\phi(\ket{\Phi}^{\otimes n})
=\bigl(2^{-j}\phi(\ket{\Phi})\bigr)^n.
\]
Taking $t$-th roots proves Theorem~\ref{thm:main} with $c=t^{-1}\log_2(2^{-j}\phi(\ket{\Phi}))>0$.
\end{proof}

It therefore remains to prove Claim~\ref{clm:gap}.

\paragraph{A spectral point with a strict gap.}
For a spectral point $\phi$ on any finite set of parties, the \emph{spectral distance} $d_\phi(a,b)=\log_2 \phi(\ket{E_{ab}})$ for $a\ne b$, with $d_\phi(a,a)=0$, is a pseudometric (distinct parties may have distance zero). Indeed, it is nonnegative by restriction to a product vector, symmetric, and satisfies the triangle inequality because $\ket{E_{ac}}$ is a restriction of $\ket{E_{ab}}\otimes\ket{E_{bc}}$ via the functional $\ket{i}\ket{j}\mapsto\mathbf{1}_{i=j}$ at $b$. Recently, OpenAI~\cite{OAI} proved a converse for Euclidean distances. We summarize the three results from~\cite{OAI} used to prove Claim~\ref{clm:gap}.

\smallskip
\begingroup
\setlength{\fboxsep}{6pt}
\setlength{\fboxrule}{0.6pt}
\noindent\fcolorbox{wire!45}{white}{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\setlength{\abovedisplayskip}{3.5pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{3.5pt plus 1pt minus 1pt}
\textbf{Euclidean prices (planar case)}~\cite[Thm.~1.1(1),(2)]{OAI}\par
For a finite noncollinear set $J\subset\mathbb R^2$, let $W(J)$ be half the perimeter of its convex hull. There exists a spectral point $\phi$ on $J$ such that
\[
W(J)\,d_\phi(a,b)=\|a-b\|_2 \qquad (a,b\in J).
\]

\smallskip
\textbf{Exact extension}~\cite[Thm.~3.1(2)]{OAI}\par
Fix a spectral point $\phi$ on $J$ and give each site $i\in J$ a nonnegative integer weight $w_i$. One can add a site $p$ and extend $\phi$ to a spectral point $\phi'$ that keeps the value of every old tensor $U$ when $p$ carries a one-dimensional factor, with
\[
\sum_{i\in J}w_i d_{\phi'}(p,i)
=\sup_{\substack{h\in\mathbb Z_{\ge1}\\0\ne U\in\bigotimes_{i\in J}\C^{2^{hw_i}}}}
\frac{\log_2 \phi(U)}{h}.
\]

\smallskip
\textbf{Midpoint uniqueness}~\cite[Cor.~3.4]{OAI}\par
If two sites $x$ and $y$ are each at spectral distance $\tfrac12d_\phi(a,b)$ from both $a$ and $b$, then $d_\phi(x,y)=0$.
\end{minipage}%
}\par
\endgroup

\smallskip
\begin{proof}[Proof of Claim~\ref{clm:gap}]
\setlength{\abovedisplayskip}{4pt plus 1pt minus 1pt}%
\setlength{\belowdisplayskip}{4pt plus 1pt minus 1pt}%
Place $A,B,C$ at the vertices of a unit equilateral triangle in $\mathbb R^2$ and $M$ at the midpoint of $AB$. The convex hull of $S=\{A,B,C,M\}$ has half-perimeter $W(S)=3/2$, so the Euclidean prices theorem gives a spectral point $\phi$ on $S$ with
\[
d_\phi(a,b)=\tfrac23\|a-b\|_2\qquad(a,b\in S).
\]
In particular, $d_\phi(A,B)=d_\phi(B,C)=d_\phi(C,A)=2/3$, so~\eqref{eq:epr} holds.

Suppose for contradiction that $\phi(U)\le 2^j$ for all $j\ge1$ and $U\in V_j$. Applying the exact extension theorem to $\phi$ on $J=S$ with weights $w_A=w_B=w_C=1$ and $w_M=0$ yields an extension $\phi'$ whose spectral distance $d=d_{\phi'}$ satisfies
\[
d(p,A)+d(p,B)+d(p,C)
=\sup_{j\ge1,\,0\ne U\in V_j}\frac{\log_2 \phi(U)}{j}\le1.
\]
The old distances are preserved, so each pair of distances from $p$ to $A,B,C$ sums to at least $2/3$. Their total is at most $1$, so all three inequalities are tight and $d(p,A)=d(p,B)=d(p,C)=1/3$. Both $p$ and $M$ are at distance $1/3=\tfrac12 d(A,B)$ from $A$ and $B$, so midpoint uniqueness~\cite[Cor.~3.4]{OAI} gives $d(p,M)=0$. By the triangle inequality, $\tfrac13=d(p,C)=d(M,C)=\tfrac1{\sqrt3}$, a contradiction (Figure~\ref{fig:mid}). Thus some $j\ge1$ and $\ket{\Psi}\in V_j$ satisfy $\phi(\ket{\Psi})>2^j$.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[scale=.58,font=\small]
\coordinate (A) at (0,0);\coordinate (B) at (3.8,0);\coordinate (C) at (1.9,3.291);\coordinate (M) at (1.9,0);
\draw[semithick] (A)--node[above left,pos=.55]{$2/3$}(C)--node[above right,pos=.45]{$2/3$}(B);
\draw[semithick] (A)--node[below,pos=.5]{$1/3$}(M)--node[below,pos=.5]{$1/3$}(B);
\draw[wire,dashed,thick] (M)--node[pos=.5,fill=white,inner sep=1.2pt,font=\footnotesize]{$1/\sqrt3$}(C);
\foreach \P/\lab/\pos in {A/A/left,B/B/right,C/C/above}{\fill (\P) circle (1.9pt) node[\pos] {$\lab$};}
\fill[wire] (M) circle (2pt);\draw[wire,thick] (M) circle (5pt);
\node[below=2pt,wire] at (M) {$M$};
\node[align=left,anchor=west] at (4.6,1.65) {Assumed bound $\phi(U)\le 2^j$:\\[2pt] $d(p,A)=d(p,B)=d(p,C)=1/3$.\\[5pt] Midpoint uniqueness: $d(M,p)=0$.\\[2pt] But $d(M,C)=1/\sqrt3\ne1/3$.};
\end{tikzpicture}
\caption{The extension forces $p$ to be a midpoint of $AB$, contradicting $d(M,C)=1/\sqrt3$.}\label{fig:mid}
\end{figure}

\end{document}